\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Parallel Evaluation of Threshold Programs with One Integer Register},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\NC}{\mathsf{NC}}
\newcommand{\PT}{\mathsf{P}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Id}{\mathrm{id}}

\newcommand{\gap}{\operatorname{gap}}
\newcommand{\ter}[1]{\texttt{#1}}
\newcommand{\arref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\title{\bfseries\fontsize{17}{20}\selectfont
Parallel Evaluation of Threshold Programs\\[2pt]with One Integer Register}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
An integer register is compared with a different threshold at each
instruction. The outcome selects a signed update and a later instruction.
Can we recover the whole execution in parallel without tabulating all
register values?

For $n$ instructions with $w$-bit magnitudes, put
$L=\max(2,\ceil{\log_2 n})$ and $B=w+L$.
We give an exact algorithm using $O(B)$ parallel rounds and $O(nBL)$
work on $O(B)$-bit words with concurrent reads and combining OR writes.
The algorithm also permits resets and reflections. A fixed Boolean circuit
has size $O(nB^2L^2)$ and depth $O(B(L+\log B))$. Thus polylogarithmic
width gives near-linear size and polylogarithmic depth.

The construction covers an interval near each threshold by a constant
number of partial paths per block and resolution. It extends a path across a block boundary by reusing its last
coarser subpath. For a fixed program, the resulting index answers a
final-value query in $O(B)$ word operations. A fixed circuit answers
$Q$ such queries using $O((n+QL)B^2)$ gates after preprocessing,
including the cost of routing all reads. Grouping resolutions gives
$O(B/\log B)$ query time on a word RAM with multiplication using
$O(nB^{1+\varepsilon})$ words for any fixed $\varepsilon>0$.

With unrestricted widths,
even the last decision of a sequence of conditional subtractions is
$\PT$-complete. At polylogarithmic width, transfers between two
registers with a conserved total reduce to the single-register problem.
Transfers among three registers can simulate every computation in
deterministic polynomial time and polylogarithmic space simultaneously.
\end{abstract}
\endgroup

\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author asked how to parallelize computations that repeatedly update
a shared encrypted state. In discussions with OpenAI's Codex, he chose to
generalize from ordered payments to independent thresholds and signed
updates. He asked how much work this would require and how to account for
private memory accesses. He directed the study of asymptotic bounds
separately from experiments on encrypted data.

GPT-6 in Codex developed the construction using several resolutions,
the argument for extending paths across block boundaries and the proofs.
It searched the literature, wrote the reference implementations, tested
them against sequential execution, formalized path stability and local
transfer identities in Lean and drafted the manuscript.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

How much parallel work does it take to recover a sequence of decisions
when each decision changes the value tested next? Consider the recurrence
\begin{equation}\label{eq:basic}
 b_i=[x_i\ge t_i], \qquad x_{i+1}=x_i+b_i\Delta_i,
 \qquad 0\le i<n .
\end{equation}
The thresholds $t_i$ and changes $\Delta_i$ are arbitrary integers given
in advance. The goal is to compute all $n$ bits and the final value from
these data and $x_0$. A serial loop takes $O(n)$ operations.
If there are only $m$ possible register values, one can tabulate each
transition and compose adjacent tables by parallel lookup
\cite{MMS}. This costs $O(nm)$ work in $O(\log n)$ rounds with concurrent
reads. Even the initial value can range over exponentially many possibilities
in the bit width.

A motivation comes from fully homomorphic encryption~\cite{Gentry}.
An evaluator may receive every input to~\eqref{eq:basic} at once, yet a
direct implementation places $n$ encrypted comparisons in sequence.
Computing tables of transitions raises a second issue. An intermediate
register value used as an address can itself be secret. We count the
work of constructing the tables and give a Boolean circuit in which all
connections are fixed before any input is known.

\pa{Model}
We allow the decision to change the control flow as well.
A \emph{threshold program} has instructions $0,\ldots,n-1$ and a halt
address $n$. It starts at $0$ with register $x_0$. At instruction $i$
with incoming register $x$, it computes
\begin{equation}\label{eq:program}
 b=[x\ge t_i],\qquad x\gets a_{ib}x+c_{ib},\qquad
 i\gets j_{ib},
 \qquad a_{ib}\in\{-1,0,1\},\quad i<j_{ib}\le n .
\end{equation}
All three operations use the same instruction $i$. The \emph{trace}
gives, at each address, the selected bit or a symbol $\bot$ for an
unvisited instruction. The register uses exact integer arithmetic.
For $n,w\ge1$ assume $|x_0|,|t_i|,|c_{ib}|<U=2^w$.
All logarithms have base two. Set
\[
 H=\ceil{\log n},\qquad L=\max(2,H),\qquad B=w+L .
\]

\begin{theorem}\label{thm:main}
The final value, trace and register values at all visited instructions of
a threshold program can be computed exactly with the following bounds.
\begin{enumerate}
\item On a parallel machine with $O(B)$-bit words, concurrent reads and
combining OR writes, $O(nBL)$ work and $O(B)$ rounds suffice.
The final value alone requires only exclusive writes. For large
widths Proposition~\ref{prop:comb} further reduces the work.
\item There are logspace-uniform Boolean circuits of bounded fan-in with
size $O(nB^2L^2)$ and depth $O(B(L+\log B))$. For fixed $n,w$, the
instructions, including both destinations at every branch, and the
starting value are all inputs to the same circuit.
Proposition~\ref{prop:comb-circuit} gives a further tradeoff between
size and depth.
\end{enumerate}
\end{theorem}

For $w=O(\log n)$, the circuit has size $O(n\log^4 n)$ and depth
$O(\log^2 n)$. For $w=\Theta(\log^2 n)$ the size is still
$n\log^{O(1)}n$, whereas a table with one entry for each starting
value already has superpolynomial size. The width restriction in this
comparison matters. We show in Section~\ref{sec:limits} that with
unrestricted widths even the last bit in~\eqref{eq:basic} is
$\PT$-complete under logspace reductions.

\subsection{Proof idea}

Suppose the register starts at either $100$ or $103$. A conditional
subtraction of $27$ above threshold $50$ takes the two states to $73$ and
$76$. Both states fail a subsequent test at $90$ and remain unchanged. A test at $75$ can distinguish them. Until the first disagreement,
the distance cannot grow. At the disagreement we can locate \emph{both}
register values near a known number, namely the current threshold.

We store partial paths from a few starting values on either side of
each threshold. Each path has an exact affine action. Its first decision
is specified by the choice of side. All later decisions are separated
from their thresholds by a prescribed margin. A path can stop just
before a comparison with small margin. We use a finer grid there to
continue. Rounding chooses which path to follow. Applying the path's
affine action to the original register keeps the computation exact.

The obstacle is the boundary between two consecutive blocks of
instructions. An arbitrary value leaving the left block can be far from
the threshold at its destination. There need not be a suitable grid
point there. To cross the boundary, we remember a suffix $P$ of the
path leaving the left block. That suffix is itself a record at a coarser
resolution. At that resolution we have already processed the union of
the two blocks. Its record extends $P$ to some $P Q$. Replacing $P$ by
$P Q$ either takes us out of the union or lands us close to a threshold
inside the right block. The latter case needs just one lookup in the right
child at the current resolution.

We first implement this argument with $O(L)$ grid points per
instruction at each resolution and block length. Then we reduce
the number of records to a constant by working with whole intervals
of starting values. To decide whether a path is valid on such an
interval, we also consult a few records at the \emph{finer} resolution
in the right child. This additional dependence is compatible with
$O(B)$ parallel rounds. Sections~\ref{sec:paths}--\ref{sec:parallel}
give the first construction and the circuit implementation.
Section~\ref{sec:cells} proves the sharper bounds in
Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:index}
A fixed threshold program can be preprocessed, independently of the
starting register, using the work and rounds of
Theorem~\ref{thm:main}(1). An index of $O(nB)$ words then suffices to
compute the final value for any $|x_0|<2^w$ in $O(B)$ sequential word
operations with indexed reads.
\end{theorem}

Sections~\ref{sec:index}--\ref{sec:leaks} study faster queries,
changes of origin that reduce the width, and updates with rounding or
bounded expansion. Section~\ref{sec:sc} shows why extending the
algorithm to multiple registers is difficult. At polylogarithmic
width, two registers with a conserved total still admit our parallel
algorithm. Transfers among three registers can simulate every computation
in deterministic polynomial time and polylogarithmic space simultaneously.

\subsection{Related work}

\pa{Parallel recurrences}
Kogge and Stone~\cite{KS} and Blelloch~\cite[Section~1.4]{Blelloch}
give parallel algorithms for families of recurrences with an associative
composition rule. In particular, fixed affine maps compose by multiplying
slopes and updating intercepts. Mytkowicz, Musuvathi and Schulte~\cite{MMS}
exploit the full table of transitions on a finite state space.
For~\eqref{eq:basic}, if the range of incoming states is
$[-(i+1)U,(i+1)U]$ at time $i$, all the required domains have size
$O(nU)$. Full tabulation therefore gives a direct $O(n^2U)$ work bound.
For a known invariant domain of size $m$ one can instead use the
$O(nm)$ bound above.

\pa{Piecewise representations}
Yang~\cite[Theorems~1, 5 and~6]{Yang} studies parallel evaluation
of spiking neurons by representing the map of a block as a list of
affine pieces. A hard reset replaces the state by a fixed value. For a
block of length $k$ there are at most $k+1$ pieces, leading to an exact
scan in $O(n\log n)$ work and $O(\log^2 n)$ depth. A fixed subtractive
reset with leak $0<\beta\le1$ gives a bound of $1+k(k+1)/2$ pieces.
The hard-reset scan allows general positive affine slopes on the
nonfiring branch. Our integer model restricts the slopes but permits
independently varying jumps on both branches.

Even for~\eqref{eq:basic}, the piece count can grow exponentially in
$k$. Take the $k$ thresholds $2^k,2^{k-1},\ldots,2$, with
$\Delta_i=-t_i$. On $0,\ldots,2^{k+1}-1$, successive subtractions
remove the binary digits down to the units place. There are $2^k$
distinct traces and the final value alternates between zero and one.
No affine function agrees with it at three consecutive integers.
Consequently even a representation of the final value by affine
intervals needs at least $2^k$ pieces. This example concerns the choice of
representation. The final value itself is easy to compute.

\pa{Private computation and precision}
Malik, Delaware and Kulkarni~\cite{Coil} compile encrypted control flow
by exploring, pruning and merging paths. We use a property of the
register updates to bound how many partial paths must be retained for
every input. The dependence on width is also relevant in other models.
Merrill et al.~\cite{Merrill} study the parallel complexity of
recurrent neural networks, including $\PT$-complete problems
computable by nonlinear networks at polynomial precision. In our model,
the result of Gupta, Huang and Impagliazzo~\cite{GHI} on greedy coin
change implies hardness for conditional subtractions alone.

\section{Paths near a threshold}\label{sec:paths}

\subsection{Valid paths and stability}

A path is a sequence of edges with matching addresses. The path need
not reach the halt address. Write $F_P$ for the map obtained by applying
the updates of $P$ without checking the branch conditions. In particular,
$F_\varnothing=\Id$ and $F_{PQ}=F_Q\circ F_P$. For the program
in~\eqref{eq:program}, $F_P(x)=ax+c$ with $a\in\{-1,0,1\}$. A path is
\emph{valid at $x$} if its branch conditions select precisely its edges
when started with register $x$. Validity also fixes the next address.

For a comparison with threshold $t$ define the integer gap
\[
 \gap(x,t)=
 \begin{cases}
    x-t & x\ge t,\\
    t-1-x & x<t.
 \end{cases}
\]
This is the distance to the nearer of $t-1$ and $t$. It is
$1$-Lipschitz as a function of $x$. A perturbation of magnitude at most
the gap preserves the decision. We measure the gap of a test on a path
at the value of the register \emph{before} that test.

\begin{lemma}[Reuse of a path]\label{lem:stability}
Suppose $P Q$ is valid at $z$, $P$ is valid at $y$ and $|y-z|\le e$.
Every edge of $Q$ on the trajectory from $z$ has gap at least $e$.
Then $P Q$ is valid at $y$, the gap of each test in $Q$ decreases by at
most $e$, and $|F_{PQ}(y)-F_{PQ}(z)|\le e$.
\end{lemma}
\begin{proof}
Each selected edge has a $1$-Lipschitz update. Hence any common prefix,
including $P$, leaves the register values at distance at most $e$.
Induct over the remaining edges. At each step the bound on the gap
ensures that the next decision agrees, and the Lipschitz property of
the gap bounds its change.
\end{proof}

The lemma makes no continuity assumption across a threshold. For
example, an edge can reset the register to an arbitrary allowed constant
while the other edge leaves it unchanged.

\subsection{Blocks and grids}

For $0\le\ell\le H$ partition the instruction addresses into aligned
blocks of length $2^\ell$, truncating the last one at $n$. An instruction
$i$ lies in a unique block $I_\ell(i)$. A path in that block
\emph{exits} if its next instruction is outside the block, including
address $n$. Otherwise it \emph{stops} at that next instruction, which
it has yet to execute. Since the destinations increase strictly, an
exiting path can never reenter its block.

Take the least integer $S\ge1$ with $L2^S\ge (n+2)U$. For each
resolution $s=0,\ldots,S$ define
\begin{equation}\label{eq:scales}
 h=2^{S-s},\qquad D=Lh .
\end{equation}
Thus $S=O(B)$ and at the last resolution $h=1$.
Let $J_i=[-(i+1)U,(i+1)U]\cap\Z$. A trajectory starting from any
$x\in J_i$ at $i$ stays in $J_j$ at every later visited address $j$.
Indeed, an update increases absolute value by at most $U$, and each
edge advances the address by at least one.

For $i>0$ take rows indexed by $(i,b,k)$, where $b\in\{0,1\}$
and $0\le k\le 5L$. The \emph{center} of a row is the indicated value
projected to the nearest point of $J_i$,
\begin{equation}\label{eq:centers}
 v_{s}(i,0,k)=\operatorname{proj}_{J_i}(t_i-1-kh),\qquad
 v_{s}(i,1,k)=\operatorname{proj}_{J_i}(t_i+kh).
\end{equation}
The two base points $t_i-1$ and $t_i$ belong to $J_i$, so projection
preserves the side of the test. At $i=0$ use just one special row with
center $x_0$ at every resolution. We will replace this row by a full
grid when preprocessing a fixed program.

\begin{lemma}[Two choices of a row]\label{lem:grid}
For $i>0$ and $x\in J_i$ with $\gap(x,t_i)\le 5D$, take the row
on the side $[x\ge t_i]$ with index
$k=\floor{\gap(x,t_i)/h+1/2}$. Its center differs from $x$ by at
most $h/2$, and equals $x$ if $h=1$.
Also, for $s>0$, each row at spacing $h$ has a row at spacing $2h$
on the same side with centers at distance at most $h$.
\end{lemma}
\begin{proof}
Rounding gives the first bound before projection, and projection
cannot increase distance to $x$. For the second bound, use index
$\floor{k/2}$ at spacing $2h$ and apply the same projection to both
points. The special row stays fixed.
\end{proof}

\section{Building the tables}\label{sec:tables}

For each $(s,\ell)$ we build a table $T_{s,\ell}$ with
$N=1+2(n-1)(5L+1)$ rows. The record in a row at $i$ represents a
nonempty path within $I_\ell(i)$ starting at $i$. It gives the next
address and the exact map of this path. References to earlier records
describe the path itself. We never copy a list of all its edges.

\subsection{Invariants}

We require the following three properties at all resolutions and lengths.

\pa{Validity}
The path is valid at the center of its row. For $h>1$, every executed
test except the first has a large enough gap, and the next test at an
internal stop has a small enough gap. More precisely,
\begin{align}
 2\gap(x,t)&\ge 3D-\ell h
   &&\text{at every executed test after the first},\label{eq:lower}\\
 2\gap(x,t)&\le 3D+\ell h
   &&\text{at an internal stop}.\label{eq:upper}
\end{align}
Here $x$ is the incoming value at the test in question. When $h=1$
we drop the gap bounds and require that every record exit its block.

\pa{Extension}
For $\ell>0$, the path in $T_{s,\ell}$ extends the path of the
same row in $T_{s,\ell-1}$. It leaves that path unchanged if the
child record stops, starts in the right child or jumps out of the
whole parent. Any added edges lie in the right child. A truncated block
with only a left child inherits all the records of that child.

\pa{Factorization}
For $s>0$ an exiting record has a decomposition $A P$. The prefix
$A$ may be empty. The suffix $P$ is exactly the path of an exiting
record of $T_{s-1,\ell}$ in this same block. We store its row index
and also the action and references for $A$. Let $y$ be the register
immediately after $A$ on the trajectory from the current center and
let $z$ be the center of the coarser row. We require
\begin{equation}\label{eq:factor}
 2|y-z|\le(\ell+2)h.
\end{equation}
Since $P$ is valid at both inputs, they select the same first edge.
No factorization is needed on an internal stop.

\subsection{The construction}

\begin{theorem}\label{thm:construction}
The tables satisfying all three invariants can be built in increasing
order of $s+\ell$. Each record takes a constant number of word
operations and reads from the program and the tables $T_{s,\ell-1}$
and $T_{s-1,\ell}$ that exist.
\end{theorem}

\begin{proof}
We give the algorithm and prove its invariants together by induction
on $s+\ell$.

\pa{Base cases}
If $s=0$ or $\ell=0$, execute just the first instruction. In a
singleton block this exits. At $s=0$ the register at any next instruction
is in its valid interval, so the gap is at most $(n+2)U\le D$.
This permits an internal stop and proves extension at this resolution.
For a singleton with $s>0$, choose the coarser row of
Lemma~\ref{lem:grid} and take $A$ empty. It executes the same edge
and~\eqref{eq:factor} follows.

\pa{Records that can be copied}
For $s,\ell>0$, first inspect the record at the same row in
$T_{s,\ell-1}$. Copy it unchanged whenever it starts in the right child,
stops in the left child or exits the entire parent. Equations
\eqref{eq:lower}--\eqref{eq:factor} only become weaker. For a copied
exit, the coarser suffix in the child is also an exit of the coarser
parent with the same path. This follows from extension at $(s-1,\ell)$,
since the suffix starts in the right child or jumps out of the parent.

\pa{Crossing the boundary}
The remaining case starts in the left child and exits it into the
right child. Write the left path as $A P$ using its factorization.
Read $T_{s-1,\ell}$ at the stored row for $P$. By extension this
record has path $P Q$, with $Q$ entirely in the right child.
Use the path $A P Q$ by composing $F_{P Q}$ with $F_A$.
The suffix $P$ of the left path occurs just once.
Figure~\ref{fig:join} shows the two possible continuations.

\begin{figure}[ht]
\centering
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lcc|cc@{}}
\toprule
 & \multicolumn{2}{c|}{Left child} & \multicolumn{2}{c}{Right child}\\
\midrule
Current resolution, left record & $A$ & $P$ & & \\
Coarser resolution, parent record & & $P$ & $Q$ & \\
Current resolution, right record if needed & & & & $R$ \\
\midrule
New parent record & $A$ & $P$ & $Q$ & $R$ if needed \\
\bottomrule
\end{tabular}
\caption{An exit from the left child stores the row for $P$. Reading
that row one level higher in the block tree supplies $P Q$. If $P Q$
stops inside the right child, its stopping test locates the grid for
a possible continuation $R$. The widths of the columns do not represent
path lengths.}
\label{fig:join}
\end{figure}

Let $p=\ell h$ and let $e=|y-z|$ be the displacement at entry to $P$
given by the left factorization. Thus
\[
 2e\le (\ell+1)h=p+h,\qquad h\le p\le D.
\]
The first instruction of the coarser record lies in the nonempty $P$.
Every test in $Q$ is therefore covered by~\eqref{eq:lower} at spacing
$2h$, where its doubled gap is at least $6D-2p$. We have
\begin{equation}\label{eq:coarse-budget}
 6D-2p-2e\ge 3D-p>0 .
\end{equation}
The left path already establishes validity of $P$ at $y$. By
Lemma~\ref{lem:stability} the extension is valid and all its new tests
satisfy~\eqref{eq:lower} whenever that bound is required.
If $P Q$ exits the parent, use $A$ and $P Q$ as the new factorization.
The displacement at the start of its suffix has not changed.

\pa{Continuing inside the right child}
Suppose $P Q$ stops before an instruction $j$ in the right child.
Evaluate the exact map of $A P Q$ on the current center to get $u$,
the actual incoming register at $j$. Its distance from the coarser
record's terminal register is at most $e$. By~\eqref{eq:upper} and
the Lipschitz property of the gap,
\begin{equation}\label{eq:covered}
 2\gap(u,t_j)\le 6D+2p+2e\le 10D .
\end{equation}
This is the reason for the radius $5D$ of our grids. If $h>1$ and
$2\gap(u,t_j)\le3D$, stop here. This satisfies~\eqref{eq:upper}.

In all other cases choose the nearest row on the correct side at $j$
by Lemma~\ref{lem:grid}. Append the path $R$ of this row in
$T_{s,\ell-1}$. When $h>1$, its first test agrees at $u$ and has doubled
gap greater than $3D$. The row center differs from $u$ by at most $h/2$.
By Lemma~\ref{lem:stability}, all subsequent tests in $R$ remain valid.
Their doubled gaps are at least
\[
 (3D-(\ell-1)h)-h=3D-\ell h .
\]
At an internal stop the doubled gap is at most
$(3D+(\ell-1)h)+h=3D+\ell h$.
When $h=1$, the row choice is exact and $R$ always exits. The argument
using the coarser resolution still applies since its spacing is $2$.

If $R$ exits, write its right-child factorization as $A'P'$. Use
$A P Q A'$ and $P'$ as the new factors. The coarser parent keeps $P'$
unchanged since it begins in the right child. Starting $R$ at $u$ changes
the value after $A'$ by at most $h/2$, so the doubled displacement at
the start of $P'$ is at most
\[
 ((\ell-1)+2)h+h=(\ell+2)h .
\]
This proves factorization. All cases preserve the original child path as
a prefix and use a bounded number of earlier records.
\end{proof}

\pa{The answer}
The block at $\ell=H$ contains every instruction. By validity at
$s=S$, the special row at $0$ exits at $n$ and gives a valid path from
$x_0$. Since the program is deterministic, this is its unique execution.
In particular, the choice at equality is exact.

\section{Parallel work and circuits}\label{sec:parallel}

\begin{proposition}\label{prop:point-cost}
The construction of Section~\ref{sec:tables} evaluates the program
and recovers its trace in $O(nBL^2)$ word operations and $O(B)$ rounds.
The corresponding Boolean circuits have size $O(nB^2L^3)$ and depth
$O(B(L+\log B))$, with the machine model and uniformity of
Theorem~\ref{thm:main}.
\end{proposition}

\subsection{Word operations and recovery of the trace}

The word machine supports indexed reads, addition, subtraction,
comparisons, Boolean operations and shifts on $O(B)$-bit words
in constant time. The grid spacings are powers of two. Centers can be
generated from the row indices by shifting and adding. Clipping and
rounding to the nearest grid point also take constant time.
A path has at most $n$ edges, so the intercept in its affine action has
magnitude at most $nU$. Even the unclipped grid offsets are $O(nU)$ by
minimality of $S$. These values all fit in $O(B)$ bits, as do addresses
of the tables. A record takes a constant number of words.

There are $(S+1)(H+1)N=O(nBL^2)$ records. For a fixed sum $s+\ell$,
all records can be formed in parallel by
Theorem~\ref{thm:construction}. The $S+H+1$ sums give $O(B)$ rounds.
The forward computation writes each record at a separate location,
and its last table contains the final affine action.

To recover the trace, give each record two distinct outputs for its
full path and for its prefix $A$, when present. Each output is an edge,
the empty path, a copy or a concatenation of a constant number of
earlier outputs. Use a separate copy operation even where no data
change. Then all references can be local to the immediately preceding
tables, with a constant number of auxiliary operations per record.
For example, extending $A P$ to $A P Q$ references the prefix output
of the left record and the full output of the coarser parent record.

Mark the final full output, and process the tables in reverse order.
A marked copy or concatenation marks its inputs. Combine competing
marks by Boolean OR. Induction on this graph shows that the marked
leaves are exactly the edges in the final path. Strictly increasing
addresses ensure that no instruction of that path occurs twice.
A mark at each leaf specifies the instruction and its chosen side.
Two bits per instruction suffice to distinguish the two decisions
and the absence of a visit. All marks can be propagated in $O(B)$
rounds with $O(nBL^2)$ work.

Finally put the selected affine map at every visited instruction and the
identity at each skipped instruction. An associative prefix scan in
address order gives the register values. This costs $O(n)$ additional
word work and $O(L)$ rounds~\cite{Blelloch}.

\subsection{Routing without input-dependent wires}

A read whose address depends on the data must be implemented by gates.
An important feature of the construction is that the \emph{table} for
each request can be fixed independently of the data. Its row address
has $O(L)$ bits even when $w$ is much larger. This allows us to apply
the short-key sorting theorem of Holmgren and Rothblum.

\begin{lemma}[Holmgren and Rothblum {\cite[Lemma~6]{HR}}]\label{lem:hr}
For $1\le k\le m$, there are logspace-uniform Boolean circuits sorting
$M$ records of $m$ bits by their first $k$ bits, of size
$O(Mm\log M)$ and depth $O(k+\log M)$.
\end{lemma}

\begin{lemma}\label{lem:read}
From a table of $O(N)$ words of $O(B)$ bits, a batch of $O(N)$
arbitrary reads can be performed by a circuit of size $O(NBL)$ and
depth $O(L)$. The same bounds suffice to compute the OR of all one-bit
messages sent to each address.
\end{lemma}
\begin{proof}
Make a source record for each table location and a request record
for each read. Sort by address, with a bit in the key putting each
source before requests at its address. Include a distinct original
position in each payload. The key has $O(L)$ bits and the record
$O(B)$ bits, so Lemma~\ref{lem:hr} gives the claimed cost.
For every position find the last source in its inclusive prefix.
The operation that returns the last marked element of two arguments,
or a null symbol if neither is marked, is associative. Its bit circuit
uses a single selection bit for the entire payload, with $O(B)$ gates
and constant depth. A prefix scan thus has size $O(NB)$ and depth
$O(L)$ with bounded fan-in. Sort the augmented records by original
position to return every answer to its request. Repeated requests
are allowed.

For the OR operation, use the same first sort. Associate with a request
of bit $b$ the function $z\mapsto z\lor b$, and with a source the
constant-zero function. A suffix scan of these one-bit functions
under composition gives each source the OR over the requests strictly
following it up to the next source. Use an exclusive suffix, with
functions applied from right to left starting at zero. A second sort
by original position restores the order of the sources.
\end{proof}

All sizes here can be padded to public bounds. We use logspace
uniformity with the dimensions given in unary. For large $B$, one
can also obtain Lemma~\ref{lem:read} using only $O(L)$-bit records in
the sorting theorem. Split the payload into $O(\ceil{B/L})$ pieces,
give each a copy of the key and position, and include the original
position as the last field of each sorting key to remove ties. The
permutations then coincide. All pieces are processed in parallel at
the same total asymptotic size.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:point-cost}]
Each table uses only a constant number of batches of reads, including
a batch for any needed successor thresholds. An unused read is directed
to a dummy row. Compute all alternatives and select the result with
multiplexers. The reverse pass uses Lemma~\ref{lem:read} for OR writes
to the two predecessor tables, and ordinary OR trees to combine marks
at leaves of the same address and side. Independent tables on a diagonal
are processed in parallel. Combining the final leaf marks costs
$O(\log B+L)$ depth.

Encode a row by concatenating the instruction, side and offset fields,
padding each field to a power-of-two range. This changes table lengths
by at most a constant factor. Arithmetic in a record takes $O(B)$ gates
of depth $O(\log B)$ by prefix adders and comparators. In particular
the slopes require only signs and zero tests, and shifts by public
counts use fixed wiring. The final prefix scan of affine actions takes
$O(nB)$ gates and depth $O(L\log B)$. Thus the total size is
\[
 O\big((S+1)(H+1)NBL\big)=O(nB^2L^3),
\]
and the depth is $O((S+H+1)(L+\log B))=O(B(L+\log B))$.
A logspace generator can enumerate the resolution, block length, row,
operation and local wire by counters. Public powers of two are specified
by their exponents. The constant $S$ can be computed by first comparing
$n+2$ with a shifted $L$, factoring out the common power $2^w$ from
the defining comparison. The resulting shifts needed for that comparison
have magnitude $O(L)$. Together with Lemma~\ref{lem:hr} and the usual
uniform prefix trees this gives the stated uniformity.
\end{proof}

\pa{A simpler routing circuit}
Batcher's bitonic sorting network~\cite{Batcher} with ordinary
comparators also suffices. It uses $O(NL^2)$ comparators in $O(L^2)$
layers per sort. This gives size $O(nB^2L^4)$ and depth
$O(BL^2\log B)$ without the short-key sorting bound.

\pa{Encrypted evaluation}
A Boolean FHE evaluator can apply this circuit to ciphertexts of the
input bits without issuing a plaintext read at a secret address.
In~\eqref{eq:basic} the client supplies one initial word and $2n$
parameter words. It can request just the $n$ decisions and one widened
final word, as for a serial evaluation. All table construction is
charged to the evaluator. These are logical inputs and outputs. The
circuit bounds do not estimate key sizes, ciphertext expansion,
bootstrapping costs or latency.

\section{Covering intervals with a constant number of paths}
\label{sec:cells}

\begin{theorem}\label{thm:cells}
The work bound in Proposition~\ref{prop:point-cost} improves to $O(nBL)$ and the Boolean size to $O(nB^2L^2)$
with the same round and depth bounds. An index for a fixed program
takes $O(nB)$ words and answers a final-value query in $O(B)$ word
operations after this improved preprocessing.
\end{theorem}

The preceding construction budgets a rounding error for each block
height. We avoid this loss by covering a whole interval of inputs
with a constant number of paths. When a path enters the right child,
we use a few \emph{finer} child records to check that a common path
continues across a neighborhood of the incoming interval.
This extra dependence is compatible with a linear number of rounds.

\subsection{Cells and path certificates}

Use the same blocks and intervals $J_i$ as before. In this section take
$S$ least with $2^S\ge(n+2)U$ and let $h=2^{S-s}$ for $0\le s\le S$.
For every instruction, including $0$, cover the part of $J_i$ with
$\gap(x,t_i)<40h$. Divide this part on each side of the threshold
into cells $X$ given by
\[
 kh\le\gap(x,t_i)<(k+1)h,\qquad k=0,\ldots,39.
\]
Ignore empty cells. The cell has diameter at most $h-1$. Its
\emph{neighborhood} $X^+$ consists of the integers in $J_i$ at distance
at most $2h$ from $X$. Each path stored at $X$ is nonempty and
\emph{robust}. It follows the prescribed first edge on the side of $X$
and, with this first edge forced, all its subsequent decisions are
correct throughout $X^+$. In particular it is an actual path throughout
$X$.

A certificate supplies a robust path and applies on a nonempty subset
of $X$. Its support is defined by one of the following rules.
\begin{itemize}
\item A stop at $j$ with action $F$ applies when
$\gap(F(x),t_j)\le 8h$.
\item An exit at the coarsest scale applies everywhere on $X$.
At other scales an exit has a factorization $AP$ where $P$ is an
exiting path in the same block at spacing $2h$, with a specified integer
$z$ in the support of that coarser exit. Write $A(x)$ for the register
just before $P$. The certificate applies when
$|A(x)-z|\le h$. The first edge of $P$ agrees with the one prescribed
on the current path.
\end{itemize}
A fixed certificate's support is a prefix or suffix of $X$, possibly
all of $X$. Indeed, each condition pulls back an integer interval of
diameter at least $2h$ under a map of slope $0$, $1$ or $-1$.
Consequently the union of any collection of such supports on one cell
is preserved by keeping only a longest prefix and a longest suffix.
We always compute support using the displayed conditions on the entire
cell, even when a path was first found by considering a smaller set.
Robustness on $X^+$ justifies this enlargement.

Keep at most two exits and two stops whose supports together cover $X$.
We also keep at most two extra stops to ensure the following extension
property. Whenever a child has an exit supported at $x$, a parent exit
or one of these extra stops is supported at $x$ and extends the child's
exiting path. An extension consists of that path followed by zero or
more edges in the right child. All exits at one cell have the same path, by determinism
on $X$, even if their factorizations differ. Thus the extension need
only preserve the exiting path alone. For a cell in
the right child we simply copy the child, and its exits are their own
extensions.

\subsection{Joining cells}

For a singleton block execute the first edge alone. At a noncoarsest
scale take $A$ empty, choose any $z\in X$ and use the coarser singleton record supported at $z$
as $P$. It exits and covers $X$ by the diameter bound. At the coarsest
scale always execute one edge alone. The next gap is at most $(n+2)U$,
so an internal stop covers $X$. If the coarsest path extends a child exit by stopping, retain this
stop among the extra stops as well. These rules satisfy extension.

Consider $X$ in the left child. Keep the ordinary child stops as
candidates. For every child exit $AP$ with witness $z$, look up a
coarser parent extension at $z$, say $PQ$. Use $APQ$ as the new path.
For some $x_*\in X$ one has $|A(x_*)-z|\le h$, hence
\[
 |A(x)-z|\le h+(h-1)+2h<4h\qquad(x\in X^+).
\]
This is within the neighborhood of the coarser cell containing $z$.
The portion $P$ is already justified by the left child. Robustness of
the coarser parent therefore proves robustness of $APQ$, including
the part $Q$ in the right child. If it exits, keep $A$ and $z$ and
use $PQ$ as the new suffix. This covers at least the old support.
The argument includes an exit that jumps over the right child.

Otherwise $APQ$ stops at some $j$ in the right child. Write $u$ for
its action and $Y=u(X^+)$. This is an integer interval in $J_j$ of
diameter at most $5h-1$. The coarser extension stops at gap at most
$16h$ from its own input $z$, so every $y\in Y$ satisfies
$\gap(y,t_j)<20h$. If $\gap(u(x),t_j)\le 8h$ throughout $X$, keep
this stop. Otherwise one point has gap greater than $8h$, so $Y$
is entirely on one side of the threshold and all its points make
the same first decision at $j$.

\begin{lemma}\label{lem:probe}
If $h>1$, a constant number of reads from the right child at spacing
$h/2$ either gives a robust continuation stopping with gap at most
$8h$ throughout $X$, or shows that the whole interval $Y$ follows a
common path to the exit of the right child.
\end{lemma}
\begin{proof}
Take every cell at spacing $h/2$ meeting $Y$. These exist by the
bound $20h$ and there are at most eleven. In each cell take a point
of intersection with $Y$ and one certificate supported there. Two
neighboring cells have overlapping neighborhoods in $J_j$, so their
paths agree until the shorter one ends. Indeed, on the intersection
they force the same first edge and then follow the deterministic
program. Thus all paths agree up to the length of a shortest one.
Store the length of a path along with its action to identify such a
path by a constant number of comparisons.
If a shortest path exits, they all exit on that path. Otherwise follow
that shortest path from $j$ up to its stop. It is valid throughout
$Y$ by the covering just proved. At its selected point the terminal
gap is at most $4h$. The distance from that point to any $u(x)$,
$x\in X$, is at most $(h-1)+2h$. Nonexpansion gives the stated bound.
\end{proof}

In the stopping case append the path from the lemma and keep this
stop. Otherwise use the ordinary right-child certificates at spacing
$h$ in the at most two cells meeting $u(X)$. Take those supported at
some point of $u(X)$ and append each in turn to $APQ$. Every such
path is a prefix of the common exiting path, so the concatenation
is robust on $X^+$. For an exit prepend $APQ$ to its prefix and keep
its coarser suffix and witness. The suffix lies in the right child
and is unchanged at the coarser parent. Supports cover $X$ because
each $u(x)$ is covered in its own cell. When $h=1$, omit the lemma
and use the same rule directly. Here $X$ is a singleton, and $Y$ lies
within distance $2$ of its unique image point. The right child's
neighborhood already gives the required robustness.

All new candidates formed from child exits extend the unique exiting
path of that child. Together they cover every point with a child exit.
Retain at most two new exits preserving the union of all exit supports.
Among new stops retain at most two preserving the union of their
supports for the extension property. Independently retain at most two
ordinary stops from \emph{all} stop candidates, including the copied
child stops, preserving that union. This proves both coverage and
extension. The extra stops are needed only to answer a coarser-parent
extension request. They do not have to be extended at the next height.

\subsection{Cost and exact termination}

Each table contains $O(n)$ records. Intersecting intervals, taking
images and preimages, and finding cell indices using shifts all take
constant word work. The three possible predecessor tables for
$(s,\ell)$ have indices
\[
 (s-1,\ell),\qquad (s,\ell-1),\qquad (s+1,\ell-1).
\]
Every dependence decreases $s+2\ell$. Thus $O(B)$ rounds and
$O(nBL)$ word work suffice. The simultaneous reads for each table
can be padded to fixed sizes.

For a full-block query begin at spacing $2^S$ and the cell containing
the input. Apply any supported path. On a stop at spacing $h>1$ the
next gap is at most $8h<40(h/2)$, so we can continue at spacing $h/2$.
For queries at spacing $1$ fix one supported path per singleton cell.
Each internal stop now points to another singleton cell in the same
table. Double the paths by following these pointers in parallel for
$H$ rounds, keeping exits unchanged. Every path contains at least one
instruction, so all resulting paths exit. This costs $O(nL)$ work.

For a single input, one may follow the $O(B)$ query steps in sequence.
In the circuit each such read can use a scan of the $O(n)$ records
of its public table. The trace is recovered by marking concatenations
as before, including the selected paths of the query. The new references
all point to a fixed number of publicly specified tables, with $O(L)$
address bits within each table. The routing and reverse marking
argument of Section~\ref{sec:parallel} gives size $O(nB^2L^2)$ and
depth $O(B(L+\log B))$. For repeated final-value queries, retain only
the full-block supports, actions and next instructions and the final
doubled singleton table, in $O(nB)$ words. This proves
Theorem~\ref{thm:cells} and hence Theorems~\ref{thm:main}
and~\ref{thm:index}.

\subsection{Reducing word work for large widths}

Binary blocks need not be balanced. We can trade additional levels of
the tree for fewer occasions when an instruction is in a left child.
The latter determines the work, because rows in right children pass
through the join unchanged.

\begin{proposition}\label{prop:comb}
In the word model the work in Theorem~\ref{thm:cells}
can be reduced, at the same round bound, to
\[
 O\left(nB\max\left\{1,\frac{L}{\log(2+B/L)}\right\}\right).
\]
\end{proposition}
\begin{proof}
Assume $n>1$. Pad the address space to $2^H$ slots, treating the
additional slots as unused. Take $q$ to be the least power of two
at least $\max(2,B/L)$, capped at $2^H$. Write the $H$ address bits
in $r=\ceil{H/\log q}$ digits of radix $q$, with a shorter leading
digit if necessary. Split each block by its next digit using a chain
of binary splits. First split off digit value zero as a left child,
then value one, and so on. The last remaining value is a right child.
Thus each address enters a left child at most once per digit, and
the height of the tree is $D=O(qr)=O(B)$.

For each resolution and digit position, allocate an array indexed by
instruction. If the digit has value $j$ other than the last, store
the row for the split that removes value $j$. If $j$ is last, store
a copy of the row at the top of that value's subblock. An instruction
in a suffix of digit values has the same row in that suffix as in
its array slot, since all intervening joins copy it from the right.
Thus any read from a suffix goes directly to this array. A read from
a single digit value uses the next digit's array, or the singleton
table if there are no further digits. This costs $O(n)$ records per
digit and resolution, including the explicit copies for last values.

Schedule an internal node at depth $d$ from the root in wave
$s+2(D-d)$ at resolution $s$, using the same rule for leaves.
A copy for the last digit value can be made at the split where that
value is the right child. Every referenced child row, including one
stored farther down a right chain, is available earlier. The reverse
marking pass accumulates OR writes for each slot until its own wave
is reached. This gives $O(B)$ rounds and $O(nBr)$ work. The case
$n=1$ is immediate.
\end{proof}

For $B\ge n^\eta$ with fixed $\eta>0$ this gives $O(nB)$ word
operations.

\subsection{Circuits for unbalanced blocks}

The same idea saves gates if we route a small batch of reads without
sorting every source record. We adapt the multiselection construction of
Holmgren and Rothblum~\cite[Sections 5--6]{HR}. The key is to sort
the requests in groups when forming the mask of requested sources.

\begin{lemma}\label{lem:sparse}
Let $M=2^H$ and $1\le m\le M$.
A batch of $m$ reads from $M$ records of $O(B)$ bits, or $m$ combining
one-bit OR writes to $M$ locations, has logspace-uniform Boolean
circuits of size $O(MB+mBL)$ and depth $O(L)$.
\end{lemma}
\begin{proof}
It suffices to treat $m=M/p$ for a power of two $1\le p\le L$
dividing $M$. Indeed choose the largest power of two at most
$\min(L,M/m)$, padding with zero messages or repeated requests.
The new batch size is at most $2(m+M/L)$.

For OR writes, group the destinations into $m$ groups of $p$.
Encode a write as its group address and a $p$-bit vector with the
message placed at the addressed coordinate and zeros elsewhere.
Sort the writes together with one delimiter per group, take the
bitwise OR within groups by a segmented scan and sort back as in
Lemma~\ref{lem:read}. This costs $O(mL^2)$ gates at depth $O(L)$,
since the vector fits in $L$ bits. This is $O(mBL)$ gates.

For reads, first send a one to each requested address by this method.
Mark one additional dummy source to avoid an empty set.
Count the $k\le m+1$ marked sources by a carry-save tree and a final
prefix adder, and mark the first $k$ outputs among $M+1$.
These steps use $O(ML)$ gates at depth $O(L)$.
By Holmgren and Rothblum~\cite[Corollary~19]{HR}, a linear-size,
constant-degree superconcentrator of depth $O(L)$ admits a routing
circuit of size $O(ML)$ and depth $O(L)$ that finds vertex-disjoint
paths between these sets. The graph and circuit are logspace-uniform.
Send each marked record with its address along its path, using
$O(B)$ gates of constant depth per vertex. The first $m+1$ outputs,
padded with dummy records past $k$, now contain a source for every
requested address. Use a reserved address for all dummy records. Their order is immaterial. Apply the two sorts
and prefix scan of Lemma~\ref{lem:read} to these outputs and the
requests, using full addresses in the keys. This costs $O(mBL)$
gates at depth $O(L)$ and permits repeated reads.
\end{proof}

\begin{proposition}\label{prop:comb-circuit}
For $n>1$ take any power of two $2\le q\le\min(L,2^H)$ and write
$r=\ceil{H/\log q}$. The bounds of Theorem~\ref{thm:cells} become
\[
\begin{array}{ll}
 O(nBr)\ \text{word work}, & O(B+qr)\ \text{rounds},\\
 O(nB^2Lr)\ \text{gates}, & O((B+qr)(L+\log B))\ \text{depth}.
\end{array}
\]
\end{proposition}
\begin{proof}
Use the tree and arrays of Proposition~\ref{prop:comb} with this $q$.
Order all pairs of digit position and digit value lexicographically,
from the most significant position and smallest value. Include a
separate step for each last value, at which we copy its subblock rows.
Give these pairs consecutive decreasing ranks $d$ ending at one,
and give singletons rank zero. Schedule a pair at resolution $s$
in wave $s+2d$. A child row comes from a later digit or a larger
value of the same digit, hence has smaller rank. This remains an
earlier wave even at resolution $s+1$. A coarser parent extension
uses resolution $s-1$ in the same split, since the suffix of a
left-child exit begins in that left child.

For a digit of radix $p\le q$, each step has $M/p$ instruction slots,
where $M=2^H$, across all prefixes. Its constant number of batches
read from arrays of $M$ slots, including the threshold array.
For reads of partially constructed arrays, wire the slots outside
the requested digit range to dummy values. Thus no dependence on unavailable rows is introduced.
The reverse OR writes use the same fixed mask. By
Lemma~\ref{lem:sparse} each step costs $O(MB+(M/p)BL)$ gates,
hence all $p$ steps cost $O(MBL)$ per resolution. Reverse marking
uses the same batch bounds, combining contributions arriving at a
slot from different steps by OR trees of depth $O(L+\log B)$
before processing the slot. The additional OR trees are linear in the number
of messages. The final doubling, query and scan fit the stated bounds. Digit positions, ranks and fixed masks
are computable in logarithmic space.
\end{proof}

Taking $q$ the largest permitted power of two at most $\max(2,B/L)$
preserves depth $O(B(L+\log B))$ and reduces size to
\[
 O\left(\frac{nB^2L^2}{\log(2+\min\{L,B/L\})}\right).
\]
Even when $B=O(L)$ one may instead choose $q$ of order $L^\epsilon$
for fixed rational $0<\epsilon\le1$, rounded down to a power of two and
at least two. This gives $O(nL^4/\log L)$ gates at depth
$O(L^{2+\epsilon}/\log L)$.

\section{Preprocessing a fixed program}\label{sec:index}

Theorem~\ref{thm:index} uses the tables of Section~\ref{sec:cells}.
At each nonfinal resolution, the right and left sides of each threshold
have at most forty cells each. The supports on a cell are prefixes
and suffixes whose union is the whole cell. Choose one longest prefix
and one longest suffix among the ordinary stops and exits, omitting
an absent type. Give the overlap, if any, to the prefix. This partitions
each cell into at most two intervals with one exact action on each.
We store these intervals with their actions and destinations, and
the doubled singleton table at the last resolution.

The indexed reads of Theorem~\ref{thm:index} can depend on the query.
Their word cost is relevant when the memory access pattern may be revealed. Using the index on a secret input requires private access to
the selected records.

\subsection{Queries by a fixed circuit}

\begin{theorem}\label{thm:batch}
After a single preprocessing circuit of the size and depth in
Theorem~\ref{thm:main}, the final values for $Q\ge1$ new inputs can
be computed by a logspace-uniform Boolean circuit of size
\[
 O\bigl(nB^2+QB^2L\bigr)
\]
and depth $O(B(L+\log B))$. The preprocessed index and all $Q$
starting registers are inputs to this second circuit.
\end{theorem}
\begin{proof}
The preprocessing outputs the full-block records of
Theorem~\ref{thm:cells}, omitting all path references and keeping
the doubled records at spacing one. At each resolution store the
records for one instruction together, including its threshold.
There are constantly many cells and certificates per instruction,
so each such record has $O(B)$ bits.

Start all queries at instruction zero. In a round for one resolution,
read the current instruction's record for each active query, routing
inactive queries to a dummy location. The cell and a supported path
can be chosen from this record using $O(B)$ gates of depth $O(\log B)$.
Apply its action to the actual input. Save the answer on an exit and
otherwise continue at the next resolution. A query that has already
exited keeps its answer unchanged. The doubled final records guarantee
termination.

For $Q\le 2^H$, Lemma~\ref{lem:sparse} supplies all reads in
$O(nB+QBL)$ gates at depth $O(L)$. Inactive queries may read
instruction zero and ignore its contents. For larger $Q$, split the
queries into batches of size at most $2^H$ and supply each batch with
the same input wires. Their total cost still satisfies this bound.
The result follows by summing over $O(B)$ resolutions.
\end{proof}

For $Q\ge n/L$ this gives $O(B^2L)$ gates per query after preprocessing.
For $Q\ge nL$ the same amortized bound includes preprocessing.
In an encrypted evaluation the records may remain encrypted throughout.
The circuit explicitly pays for routing every request.

\subsection{Grouping resolutions}

For the next result we allow the standard word RAM operations of
P\u{a}tra\c{s}cu and Thorup~\cite{PT}, including multiplication.
We use their deterministic predecessor structure on sets of
$B^{O(1)}$ integers of $O(B)$ bits each. On words of a suitable
constant multiple of $B$ bits it uses linear space and supports
updates and ranks in constant time, since
$\log(B^{O(1)})/\log B=O(1)$.

\begin{theorem}\label{thm:fast-index}
Fix $\varepsilon\in(0,1]$. Under the word RAM assumption above, an
index of $O(nB^{1+\varepsilon})$ words answers a final-value query
in $O(B/\log B)$ time. Preprocessing takes
$O(nBL+nB^{1+\varepsilon})$ work in $O(B)$ parallel rounds.
With the $O(nBL)$ preprocessing work of Theorem~\ref{thm:main} one can instead use
$O(nBL^\varepsilon)$ words and $O(B/\log L)$ query time.
\end{theorem}

\begin{proof}
Let $V=B$ for the first bound and $V=L$ for the second. Divide the
nonfinal resolutions into groups of
$r=\max(1,\floor{\varepsilon\log_6 V})$ consecutive resolutions,
allowing a shorter last group. We describe all possible outcomes of a
group separately for every starting interval retained at its first
resolution. Write $h$ for the spacing at that resolution. Each interval
has at most $h$ integers. Its action is affine. If the record exits,
we are finished throughout this interval. Otherwise the image is an
interval of at most $h$ consecutive integers. It lies in the range
of the next grid because the stopping gap is at most $8h$.

At the next resolution the cell boundaries lie on an integer lattice
of spacing $h/2$ translated by the new threshold. An interval of $h$
consecutive integers therefore meets at most three cells, each with
at most two subintervals. The preimages of these at most six intervals
under a translation or reflection are intervals. A constant map requires
just one choice. Hence each branch of the refinement is again described
by an interval of original inputs and an affine map with a next
address. Its image at this new step has cardinality at most $h/2$.
This allows iteration at the next spacing.

Iterating this refinement for the group yields at most $6^{r-1}$ intervals
of original inputs per starting interval, each with an exact affine map and
destination. The construction enumerates the refinement tree in
$O(6^r)$ operations. Each node uses a bounded number of comparisons,
reads and inverse images of cuts under a fixed affine map. Store the
intervals by left endpoint in a predecessor structure. Their maps and
destinations form a parallel array in order of left endpoint. Generate
this array by visiting the children of each node in order of their
preimages. Build the predecessor structure by insertion in $O(6^r)$
time. The number of left endpoints at most the input gives the
one-based index of the answer. Compute it by a strict rank query at
the input plus one, reserving a spare bit and translating signed keys
by a common offset. A query chooses the starting interval and performs one
predecessor search per group, followed by the exact final resolution
if needed.

All groups and starting intervals can be processed independently, with
$6^r=O(V^\varepsilon)=O(B)$ sequential steps per structure. The extra
work and storage are $O(n\ceil{S/r}6^r+n)$ and the query time is
$O(1+S/r)$. Substitution yields the bounds.
\end{proof}

\pa{Reporting the visited instructions}
If the full construction is retained, we can also return the visited
instructions in order in $O(B+v)$ work, where $v$ is the number of
visits. During preprocessing replace every copy of a path by a pointer
to its representation, and represent an empty path by a null pointer.
Concatenate two nonempty paths by a node with two children. These
operations take constant time per record since the pointers for the input
paths are already available. The $O(B)$ records selected by a query in
Theorem~\ref{thm:index} give roots of a forest. Expanding it with
multiplicity yields $v$ leaves and fewer than $v$ internal nodes, because
each internal node has two children. Storing the leaf count at each node
also allows a parallel traversal in $O(B)$ rounds, with each node passing
disjoint output ranges to its children. The height is bounded by the
number of construction stages times a constant.

\section{Effective width after changing the origin}\label{sec:width}

Large values can arise from a common displacement of both branches.
For example, consider $x_{i+1}=x_i+d_i+b_i\Delta_i$, where
the $d_i$ may be much larger than the $\Delta_i$. Subtracting the
prefix sums of the $d_i$ reduces the dynamic range. The analogous
choice for a program with forward jumps is less immediate. At a merge,
different incoming edges may disagree on the appropriate origin for
the next instruction.

\pa{A measure of width}
Call a vertex of the instruction graph with no incoming edge a source.
Fix an origin $z_0=x_0$ and set $z_i=0$ at every other source. Define
\begin{equation}\label{eq:width}
 \rho=\min_{z}\max\Bigl(\{1\}\cup
   \bigl\{|a_{ib}z_i+c_{ib}-z_{j_{ib}}|:
      0\le i<n,\ b\in\{0,1\},\ j_{ib}<n\bigr\}\Bigr),
\end{equation}
minimizing over integer origins at all nonsource instructions.
Edges into the halt address are omitted because they cannot affect any
further decision. The source convention makes the definition apply
without a preliminary reachability computation. Assigning zero at
nonsources shows $\rho\le 2U$.

\begin{theorem}\label{thm:centering}
Let $R$ be any public integer bound with $\rho\le R\le 2U$, and put
$b_* = L+\ceil{\log(R+1)}$. Without being given the minimizing
origins, one can evaluate the program in $O(b_*)$ rounds with
$O(nb_* L)$ word operations on $O(B)$-bit words. A fixed circuit has
size and depth
\[
 O(nBL^2 + n b_*^2 L^2)
 \qquad\text{and}\qquad
 O\big(L(L+\log B)+b_*(L+\log b_*)\big),
\]
respectively.
\end{theorem}

\begin{proof}
Choose one incoming edge at each nonsource instruction, breaking ties by
instruction and branch. Starting from the fixed source origins, propagate
origins $p_i$ along just these chosen edges, using
$p_j=a_{ib}p_i+c_{ib}$ on a chosen edge $i\to j$. The edges form a
forest. If $z$ achieves~\eqref{eq:width}, then on a chosen edge
\[
 |p_j-z_j|\le |p_i-z_i|+R.
\]
Thus $|p_i-z_i|\le nR$ everywhere. On \emph{every} internal edge the
residual $a_{ib}p_i+c_{ib}-p_j$ has magnitude at most $(2n+1)R$.

Use the new register $y=x-p_i$ at $i$. Its initial value is zero.
On an internal edge keep the old slope and use the residual as
intercept. Replace every edge into the halt address by a reset to zero.
At each test it suffices to compare $y$ with the threshold $t_i-p_i$
clipped to $[-K,K+1]$, where $K=n(2n+1)R$. Indeed every true incoming
$y$ belongs to $[-K,K]$, by induction over the at most $n$ updates.
Thresholds clipped at the lower endpoint are always met, and those
clipped at the upper endpoint always fail. The transformed program
therefore reproduces the trace at width $O(b_*)$. Recover each visited
value by adding $p_i$ back. Apply the original final edge of the trace to
its recovered input to obtain the true output.

To compute the origins, sort the incoming edges by destination with
markers for the instructions and select the first edge at each
destination. In the word model, two sorting networks of logarithmic
depth and $O(nL)$ comparators~\cite{AKS} suffice, the second restoring
address order. In a circuit use Lemma~\ref{lem:hr}. Propagate the
chosen actions by pointer doubling. Each instruction stores its current
ancestor and the affine map from that ancestor. Sources have identity
maps to themselves. In each round read the ancestor's pair and compose,
so after $H$ rounds all origins are known. The maps have $O(B)$-bit
coefficients. This procedure uses $O(nL)$ word operations and $O(L)$
rounds. By Lemma~\ref{lem:read}, the circuit costs for each round are
$O(nBL)$ size and $O(L+\log B)$ depth. The extra reads of successor
origins, the clipping, and the recovery of the true output by a
selection tree fit the same overall bounds. Apply Theorem~\ref{thm:main}
to the smaller program to conclude.
\end{proof}

If no public bound is supplied, the word machine may use the actual
maximum residual of the chosen forest. In a circuit whose shape must be
independent of the program data, a public bound is needed to make use of
the smaller width. In a fixed sequence of translations with the common
displacements $d_i$ above, the low edges already give residuals zero
and $\Delta_i$ on the two branches. One prefix scan suffices to find
the origins in that case.

\section{Rounded shifts and bounded expansion}\label{sec:shifts}

A branch can discard low bits at every instruction. The loss of information
causes no difficulty if the stored action includes the rounding. Even an
expanding branch is possible at a cost measured in the total number of bits
it can introduce.

\begin{theorem}\label{thm:shifts}
Permit either branch at instruction $i$ to act by
\[
 x\longmapsto \floor{\frac{a2^m x+c}{2^k}},
 \qquad a\in\{-1,0,1\},\quad |c|<U,\quad
 0\le m\le e_i,\quad 0\le k\le B .
\]
Here $e_i$ are public nonnegative integer bounds. Put
$E_i=\sum_{r=i}^{n-1}e_r$ and $B'=B+E_0$.
With variable shifts on words of $O(B')$ bits, exact evaluation
takes $O(nB'L)$ word operations in $O(B')$ rounds. A Boolean circuit
can achieve size $O(n{B'}^2 L(L+\log B'))$ and depth $O(B'(L+\log B'))$.
\end{theorem}

\begin{proof}
Set $A_i=2^{E_i}$. Distances and gaps at instruction $i$ are now
$A_i|x-y|$ and $A_i\gap(x,t_i)$. On integers the displayed update is
$2^m$-Lipschitz, since for each increment of the input by one the
output changes by at most $2^m$. For any successor $j$ we have
$2^m A_j\le A_i$. Thus distances cannot increase along a common path.
The valid interval at $i$ has radius $R_i=(i+1)U A_0/A_i$.
Every edge maps its valid interval into its successor's valid interval,
since the value at zero has magnitude at most $U$.

\pa{Cells in the scaled distances}
Use Section~\ref{sec:cells} with $2^S$ the least power of two at least
$(n+2)UA_0$. At spacing $h$ use cells $kh\le A_i\gap(x,t_i)<(k+1)h$
on each side. Use scaled distances everywhere, including in neighborhoods
and exit witnesses. Each forced path remains monotone, possibly
order-reversing. The preimage of a support interval is an interval.
It cannot cut off both ends of a cell since the image has diameter
less than $h$, and missing opposite ends of the support interval would
require a change of more than $2h$. Thus a prefix and a suffix still
suffice. At spacing $1$ all cells are singletons.

There is one issue with finer probes. An expanding update can omit
integers from the image of an interval. Use as $Y$ the integer
interval between the two extreme images of $X^+$ at $j$. All the
diameter and distance bounds used for Lemma~\ref{lem:probe} continue
to hold because they hold at the endpoints. If $h\le A_i$, the
starting cell $X$ is a singleton. Every point of $Y$ lies within
scaled distance $2h$ of the image of this singleton. Use the direct
rule for singletons, without a finer probe. Otherwise $A_j\le A_i\le
h/2$. The finer cells meeting $Y$ are consecutive on one side with
spacing $h/2$ in scaled coordinates. Their neighborhoods overlap.
Thus Lemma~\ref{lem:probe} applies and the continuation is robust
throughout $Y$. For the subsequent reads at spacing $h$, use all
cells meeting the interval between the extreme images of $X$.
There are still at most two, and supports pulled back to $X$ cover
it. Discard a candidate if its support on $X$ is empty.

\pa{Exact path actions}
Use the form
\[
 F(x)=d+2^q\floor{\frac{a x+c}{2^k}},
 \qquad 0\le c<2^k.
\]
Here $d=F(0)$ and $q$ is bounded by the sum of the $e_i$ on the path.
Each edge has this form by comparing $m$ and $k$ and taking Euclidean
quotients and remainders. To compose with
$G(y)=d'+2^r\floor{(b y+c')/2^\ell}$, write
$u=b(a x+c)+[b=-1](2^k-1)$ and $v=b d+c'$. Then
\[
 G(F(x))=
 \begin{cases}
 d'+2^r\floor{v/2^\ell}
       +2^{r+q-\ell}\floor{u/2^k}, &q\ge\ell,\\[2pt]
 d'+2^r\floor{(u+2^k\floor{v/2^q})/2^{k+\ell-q}}, &q<\ell .
 \end{cases}
\]
The correction for $b=-1$ negates a floor exactly. Moving the integral
quotient of the inner intercept into the outer constant normalizes the
new numerator.

Although denominators multiply, we may cap their exponents at
$K=\ceil{\log_2(2R_n+1)}$. For $p>K$ and $0\le z<2^p$, replace
$\floor{(a x+z)/2^p}$ by $\floor{(a x+z')/2^K}$, where
\[
 z'=\begin{cases}
 z & z<R_n,\\
 2^K-(2^p-z)&2^p-z\le R_n,\\
 R_n&\text{otherwise}.
 \end{cases}
\]
For $|x|\le R_n$ at most one of the two adjacent multiples of $2^p$
can affect the floor. The replacement preserves the distance to that
multiple, or yields zero throughout if neither can change the answer.
Exactness on each valid interval is sufficient because all intermediate
values lie in the corresponding valid intervals. Thus every operand,
including the unnormalized intermediate expressions, has $O(B')$ bits.

We can compute the preimage of an integer interval under $F$ with the
same operations. Subtract $d$ from its endpoints and divide by $2^q$,
rounding the lower endpoint up and the upper endpoint down. For the
resulting bounds $l,u$ the condition is
\[
 2^k l\le ax+c<2^k(u+1).
\]
This gives the two cuts directly for $a=\pm1$ and a constant test for
$a=0$. Thus each record still needs a constant number of word operations.
In a circuit the scaled coordinates of any accessed cell can be supplied
by storing the public exponents in its record. A shift by a variable
count costs $O(B'\log B')$ gates and $O(\log B')$ depth using a
logarithmic sequence of conditional shifts. With $O(nB'L)$ records the
routing and arithmetic costs give the stated bounds.
\end{proof}

\section{Contractions with arbitrary leak coefficients}\label{sec:leaks}

The preceding shift formulas use a particular arithmetic identity. Two
different arguments cover more general contraction factors. A rounded
integer recurrence admits exact summaries when its contracting edges
shrink distances at a sufficiently fast rate. For a recurrence on the real
line we can instead certify a path by the distance of its tests from the
thresholds.

\subsection{Rounding at every instruction}

\begin{theorem}\label{thm:leakyinteger}
Besides translations and reflections, allow edges on integers of the form
\[
 f(x)=\floor{\alpha x+c},\qquad |\alpha|\le 1-1/J,\qquad J\ge 1 ,
\]
where $J$ is a public integer. Suppose the coefficients are dyadic with
at most $w$ fractional bits, $|c|<U$, and a word multiplication takes one
round. Then the exact trace and final value can be computed in
$O(JB^2)$ parallel word rounds and $O(nJ^2 B^2L^2)$ word operations.
Here we may take $J\le n$, since for larger $J$ serial evaluation
satisfies the bounds. In particular, for polylogarithmic $J$ and $w$ the
construction still has near-linear work and polylogarithmic depth.
With unit-cost integer division the work improves to
$O(nJ^2 B^2 L)$ in the same number of rounds.
\end{theorem}

\begin{proof}
Each edge is nonexpanding on the integers and maps the valid interval at
its source into that at its destination. Only the representation of a
specified path action changes. Call an edge of the displayed form a
contraction. Collapse each run of translations and reflections in the
path into one isometry. Set $R=(n+1)U$ and
$T=J\ceil{\log_2(2R+1)}$. Keep the path up through its $T$th
contraction, or the whole path if it has fewer. This initial part
contains $O(T)$ operations after collapsing isometries.

A contraction maps an interval of diameter $d$ into one of diameter at
most $(1-1/J)d+1$. Hence after $T$ contractions the image of the
valid input interval has diameter at most
\[
 2R(1-1/J)^T + J \le J+1.
\]
It is an integer interval, since each edge is monotone and changes by
at most one between adjacent integers. Compute its endpoints by
evaluating the stored initial part at the two input endpoints. Store
the remaining action by its values at every integer of this small
interval. Evaluating a summary now takes $O(T+J)$ operations even by
scanning the table.

To concatenate paths $P,Q$, if $P$ contains at least $T$ contractions,
keep its initial part and apply $Q$ to each of its stored output values.
Otherwise extend the initial part through the requisite number of
contractions of $Q$, collapsing adjacent isometries. If a table is
needed, start at each possible value after this new initial part,
execute the unused portion of the stored initial part of $Q$, and
consult the table of $Q$ if it has one. All queries are valid because
each intermediate value belongs to its valid interval. This takes
$O(JT)$ work and $O(T)$ rounds in parallel across the small interval.
One may pad the initial parts and tables and use a prefix sum of
contraction indicators to locate the split, or simply scan the lists
within these bounds. Store trace references separately as before.
The point grids of Section~\ref{sec:tables} have $O(nBL^2)$ records
and $O(B)$ waves, proving the first bounds.

With integer division we can also compute preimages for the interval
construction. Scan the small table to find the first and last entries
whose outputs lie in a requested interval, rejecting an empty preimage.
They delimit its preimage under the tail by monotonicity. Work backwards
through the initial part. Pulling $[l,u]$ through a contraction amounts
to solving $l\le\alpha x+c<u+1$ for integer $x$. Clear denominators,
divide with the appropriate rounding and clip to the valid interval,
handling $\alpha=0$ separately. A run of isometries requires just a
translation or reflection of the endpoints. Clip each such run at its
starting address. This costs $O(T+J)$ word operations. Every forced
path is monotone and nonexpanding, so the same prefix and suffix
argument as in Section~\ref{sec:shifts} applies. All interval images
are contiguous here. The $O(nBL)$ records of Section~\ref{sec:cells}
give the improved work bound.
\end{proof}

\subsection{Real-valued recurrences with a certified margin}

\begin{theorem}\label{thm:leakyreal}
Let the input, thresholds and edge coefficients be dyadics with at
most $w$ fractional bits and magnitudes less than $U$. Use exact real
updates $x\mapsto ax+c$ with $|a|\le1$. Given $\delta=2^{-p}$,
$p\ge0$, put $B'=B+p$. In $O(B')$ word rounds and
$O(n B' L^2)$ work, with multiplication on $O(B')$-bit words,
one can either return the exact trace and a final value with absolute
error at most $\delta$, or identify an instruction on the true path
whose incoming state is at distance strictly less than $\delta$ from
its threshold. In particular, a margin of $\delta$ along the single
true execution suffices, without any promise on other trajectories.
\end{theorem}

\begin{proof}
Use the continuous gap $|x-t|$. Set $M=4(L+2)$, $D=Mh$, and halve the
power-of-two spacing $h$ down to
$h_*=\delta\,2^{-\ceil{\log_2(4M)}}$. Start with $D\ge(n+2)U$.
Choose a negative power of two $\epsilon\le 2^{-w}$ so that
$n\epsilon((n+1)U+1)\le h_*/8$. This needs only $O(B')$
fractional bits. For the two grids use base points $t-\epsilon,t$
and offsets $rh$ for $0\le r\le5M$. Keep a single exact initial row
at instruction zero.

Store approximate affine actions by rounding both coefficients to
multiples of $\epsilon$ after each composition, retaining slopes in
$[-1,1]$. Empty paths may be dropped. On its valid interval a specified
path of $m$ edges has uniform action error at most
$(m-1)\epsilon((n+1)U+1)$. Indeed the true first action maps to the
second valid interval. The approximate second action is nonexpanding
on the whole line, so the errors of the two children add. Rounding
the composed coefficients adds at most $\epsilon((n+1)U+1)$.
Rounding a final evaluation once more therefore gives error at most
$h_*/8$. This estimate concerns the forced sequence of edges whether
or not every point of the interval follows those edges.

At every precision require non-first guards to have gap at least
$3D/2-\ell h$, internal stops to have gap at most $3D/2+\ell h$,
and the input discrepancy of the last coarser record to be at most
$(\ell+1)h$, all for the true states at the row center. Keep the same
extension rule. In particular, an internal stop is allowed even at
the last resolution. At a join the coarser extension loses at most
$\ell h$ of margin. Its new guards therefore have gap at least
$3D-3\ell h$, and an internal stop has gap at most $3D+3\ell h$,
which is within the fine grid.

Compare the estimated incoming state at this stop with the threshold.
If its estimated gap is at most $3D/2$, stop. Otherwise its sign is
correct. Query the nearest right-child row on that side. The estimated
state is a multiple of $\epsilon$, so before clipping the discrepancy
to this row is at most $h/2$. Clipping cannot increase the distance
to the true incoming state. Thus the actual discrepancy is at most
$h/2+h_*/8<h$. This fits the additional allowance $h$ in each
invariant, including the bound for the last coarser record. The base
cases are unchanged. Consequently a root stop is on the true path
and has gap at most $(3M/2+L)h_*<\delta$. If the root exits,
the action error estimate gives the claimed final accuracy.
\end{proof}

\section{Unrestricted width}\label{sec:limits}

\begin{proposition}\label{prop:hard}
When the input numbers are given in binary with unrestricted width,
deciding the last bit of~\eqref{eq:basic} is $\PT$-complete under
deterministic logspace many-one reductions, even for $x_0\ge0$,
$t_i>0$ and $\Delta_i=-t_i$.
\end{proposition}
\begin{proof}
Membership follows by serial evaluation. Gupta, Huang and
Impagliazzo~\cite[Theorem~1.1]{GHI} prove that the following problem
is $\PT$-complete. Given an amount $W$, a finite set of positive coin
denominations and a designated denomination $c_*$, decide whether
repeatedly subtracting the largest affordable denomination ever
uses $c_*$. A denomination may be used repeatedly.

Start with $x_0=W$. For every denomination $c>c_*$ in decreasing order
append one block of conditional subtractions. With
$r=\max(1,\ceil{\log(W+1)})$, use costs $2^a c$ in descending
order of $a$ from $r-1$ to $0$.
For an incoming amount $x\le W$, the trials take the digits of
$\floor{x/c}$ in descending order, since the quotient is less than
$2^r$. They leave the same remainder as the greedy algorithm after it
finishes with denomination $c$. End with a single conditional subtraction
of cost $c_*$. Its bit is one precisely if the greedy algorithm uses
$c_*$.

The reduction need only keep input positions and counters. It can order
the denominations by repeated comparisons of their binary strings and
emit multiples by appending zeros. The list length and output width are
polynomial in the input length.
\end{proof}

The proposition precludes a logspace-uniform polynomial-size circuit
family of polylogarithmic depth in the \emph{total encoding length} for
all widths unless $\PT=\NC$. The dependence on $w$ in
Theorem~\ref{thm:main} is consistent with this implication.

\section{A computational boundary at polylogarithmic width}\label{sec:sc}

Let $\mathsf{SC}^k$ denote the languages decided simultaneously in
deterministic polynomial time and $O(\log^k m)$ work space on inputs of
length $m$, and let $\mathsf{SC}$ be their union. The relation of
$\mathsf{SC}$ to $\NC$ is a classical question in parallel complexity
\cite{CFL}. Two simple extensions of the model can simulate every such
computation.

\begin{theorem}\label{thm:sc}
For every fixed integer $k\ge1$, consider the last decision of a list
of $n$ instructions with nonnegative registers of
$(\ceil{\log_2(n+2)})^k$ bits, rejecting on overflow or underflow.
The integer operands fit in the same width, and the last instruction
must contain a test. In each of the following models this problem is
$\mathsf{SC}^k$-complete under deterministic logspace many-one reductions.
\begin{enumerate}
\item Two registers. An instruction tests one register against a positive
cost. If the test succeeds, it subtracts the cost from this register and
adds a specified nonnegative integer to the other.
\item One register. Each instruction is either a conditional subtraction
of its positive cost or unconditional doubling.
\end{enumerate}
\end{theorem}

\begin{proof}
The serial simulation gives membership. Fix a machine using
$O(\log^k m)$ work space and polynomial time. Its successive configurations
can be computed by a polynomial number of Boolean layers of width
$O(\log^k m)$ with fan-in two. For clarity, retain the work tape, head
positions and control state, keeping halting configurations fixed.
To read the input, scan its positions in order, accumulating the disjunction
of the input literals masked by equality with the input head position.
Copy the configuration during this scan. A work-tape update can likewise
use a scan and a second copy of the tape. These operations use only a
constant number of copies and $O(\log m)$ additional bits. Layer, position
and gate counters suffice to generate the construction in logspace.

Use two wires for each Boolean quantity and its complement. De Morgan's
laws give AND and OR layers, with copies obtained by repeating an input.
Include a permanent true gate, copied from layer to layer. For each input, the reduction selects the source of each literal wire. An occurrence of a true input literal in a layer receives
a wire from the preceding true gate and a false literal receives no wire.
Pad each layer to the same width $s=O(\log^k m)$ with unused gates.
Initialize the first layer from the known starting configuration.

Represent a layer by $s$ base-eight digits. Each digit counts true incoming
wires with multiplicity, hence is in $\{0,1,2\}$. Scan from the highest
digit downwards. Write $D$ for the current place value, $q=1$ for OR or
$q=2$ for AND, and $A$ for the sum of the place values of the outgoing
wires in the next layer, again with multiplicity.

In the two-register model, begin with the encoded layer in $X$ and
$Y=0$. Test $X$ against $qD$, subtracting $qD$ and adding $A$ to $Y$
on success. This tests the gate because the lower digits contribute less
than $D$. The remaining digit is at most one, so a second conditional
subtraction of $D$ with zero credit clears it. No carry occurs in $Y$.
At the end $X=0$ and $Y$ encodes the new layer. Interchange their roles.

In the one-register model use the upper $s$ digits for the old layer
and the lower $s$ digits, initially zero, for the new one. Use a first
cost of $qD-A$ and a second cost of $D$. All occupied places lower than
$D$ contribute at most $2D/7$ together, and $A\le 2D/7$. Consequently
the first cost is positive and affordable exactly when the current digit
is at least $q$. It deposits the new contributions without carries and
the second cost clears the residue as before. After the scan, $3s$
doublings move the new layer to the upper half and clear the lower half.

Place the designated output gate first in the final layer. Its first
test is the last instruction. All costs and register values fit in
$6s+O(1)$ bits. We can increase $n$ by polynomial padding before this
test, using unaffordable costs, so that the stipulated width suffices.
Each digit of a cost can be emitted in logspace by counting the wires to
that position and, for subtraction, recomputing lower borrows. This gives
both reductions.
\end{proof}

Consequently, a logspace-uniform $\NC$ algorithm for either model at
every polylogarithmic width would imply $\mathsf{SC}\subseteq\NC$.
The theorem does not rule out that containment.

\subsection{Conserved transfers on two and three registers}

An ordinary transfer of a positive amount $c$ from $X$ to $Y$ tests
$X\ge c$ and, if successful, replaces $(X,Y)$ by $(X-c,Y+c)$.
No other operation is allowed. The total is conserved. This restriction
changes the number of registers needed for the simulation.

\begin{corollary}\label{cor:transfer}
For two registers the main parallel bounds apply to arbitrary lists
of ordinary transfers. For three registers the last transfer decision
is $\mathsf{SC}^k$-complete under the width convention of
Theorem~\ref{thm:sc}, even on the restricted domain where the total
fits in a register.
\end{corollary}

\begin{proof}
For two registers let $C=X+Y$. A transfer from $Y$ tests
$X<C-c+1$ and, on success, adds $c$ to $X$. A transfer from $X$
uses the original test and subtraction. Both are single-register
instructions with at most a constant number of extra bits. If overflow
is to cause rejection, compare all recovered balances with the limit
and combine the flags by OR.

For three registers use the layered simulation above. Put $P=8^s$.
Store alternate layers in $X$ with the ordinary place values and in
$Y$ with all place values multiplied by $P$. A third register $Z$
holds the balance of a fixed total $8P^2$. At the start of each
layer the destination is empty. The aggregate of digits in $X$ is
at most $2(P-1)/7$, and that in $Y$ is at most $2P(P-1)/7$,
outside the temporary operations below. As before let $F=qD$ be
the cost in the source encoding and $A$ the credit in the
destination encoding.

For a gate from $X$ to $Y$ with $A>0$ we have $A\ge P$ and
$F\le P/4$. Execute
\[
 Z\xrightarrow{A-F} X,\quad X\xrightarrow{A} Y,\quad
 X\xrightarrow{A-F} Z .
\]
The first transfer always succeeds. The second succeeds exactly when
the old $X$ was at least $F$. On success the remainder $X-F$ is less
than $A-F$, and on failure the last transfer refunds the advance.
For $A=0$ use $X\xrightarrow{F} Z$ alone.

For a gate from $Y$ to $X$, where $F\ge P$, execute
\[
 Y\xrightarrow{F} X,\quad X\xrightarrow{F-A} Z .
\]
The prior $X$ and the credit $A$ are each at most $2(P-1)/7$.
Thus $F-A$ is positive and exceeds the prior $X$. The second
transfer succeeds exactly when the first did and leaves precisely
the intended increment $A$.

In both directions clear the residual digit by transferring $D$
from the source to $Z$. The total guarantees enough funds for every
advance. The designated output gate only needs its test, implemented
by one transfer of $F$ from the source to $Z$. As before pad with
unaffordable amounts larger than the total. This uses $6s+O(1)$
bits and only a constant number of ordinary transfers per gate.
Membership follows by serial simulation.
\end{proof}

\section{Conclusion and Open Questions}

A single register suffices for computations with a large number of
distinct paths, yet exact evaluation admits nearly linear work and
polylogarithmic depth at polylogarithmic width. The argument depends on
the fact that a close test locates the entire register and that a common
path controls how far two registers can separate.

Can the work for $w=O(\log n)$ be reduced to $O(n)$ word operations at
polylogarithmic depth? In the circuit model, can the special pattern of
reads between adjacent resolutions be exploited to reduce the cost of
routing? The preprocessing result raises a related question. How much
space is needed to answer a final-value query in $O(B/\log B)$ time?
A better answer for the index could also reduce the cost of evaluating
a fixed program on many encrypted inputs.

\appendix
\section{Formal verification}\label{sec:verification}

The proofs use Lean 4.37.1. Each file below uses the namespace of
the same name. The checked statements are local lemmas. Instruction
addresses, construction of the tables, the induction proving coverage,
work and circuit bounds, the extensions and the reductions are proved
in the text. The code implementing the tables has no formal proof.

\pa{Path stability}
The file \ter{Anchors.lean} imports \ter{Std} and treats lists of
selected edges.
An edge includes an integer threshold, a Boolean choice and an update
assumed to be $1$-Lipschitz on integers. The statement \ter{affine\_lip}
proves this condition for $ax+c$ with $a\in\{-1,0,1\}$.

The predicate \ter{Safe} requires that every selected edge be valid and
that its doubled gap be at least a specified margin. The predicate
\ter{Cert} exempts the first test from the positive margin requirement.
The following are the local results used in Sections~\ref{sec:paths}
and~\ref{sec:tables}.
\begin{itemize}
\item \ter{near\_refl}, \ter{near\_triangle}, \ter{gap\_lip} and
\ter{run\_lip} give the distance properties, including nonexpansion
along a specified path. Theorems \ter{accept\_reuse} and
\ter{safe\_reuse} transfer a margin $m$ to $m'\ge0$ at displacement
at most $e$ when $m'+2e\le m$. Theorem \ter{endpoint} transfers an
upper bound on the terminal gap with additive loss $2e$ in doubled units.
\item \ter{run\_append}, \ter{safe\_append} and \ter{cert\_append}
describe concatenation. Theorem \ter{extend} joins traces $A P$ and
$P Q$, assuming $P$ nonempty, the two certificates and the displacement
and margin inequalities at the start of $P$. Theorem \ter{join\_right}
assumes a nonempty left path, certificates for both paths and the first
right decision at the actual input with doubled gap at least $m$.
In both cases the target margin is $m\ge0$, the displacement is at
most $e$ and the reused certificate has margin at least $m+2e$. Both conclusions certify the concatenation and bound
the terminal displacement.
\item \ter{crossing\_budget} checks the inequalities for the coarser
record assuming $0<h\le p\le D$ and $2e\le p+h$.
Theorem \ter{right\_budget} checks the right-child inequalities for
$2e\le h$. Theorem \ter{cert\_exact} gives validity of every edge from
a certificate with nonnegative margin.
\end{itemize}

\newpage
\pa{Interval cells}
The file \ter{Cells.lean} imports \ter{Anchors}.
Theorem \ter{support\_cut} proves that membership in $[a,b]$ on an
interval of diameter at most $b-a$ requires at most one cut.
The predicate \ter{Forced} ignores the first test and requires all
later decisions to hold. Theorem \ter{forced\_append} splits this
condition after any nonempty prefix. Given $|x-y|\le3h-1$ and
$|F_A(y)-z|\le h$, theorem \ter{halo} bounds $|F_A(x)-z|$ by
$4h-1$. Theorem \ter{extend\_forced} also assumes $P$ nonempty,
$A P$ forced at $x$, $F_A(x)$ in a prescribed domain and $P Q$
forced throughout that domain within $4h$ of $z$. It proves $A P Q$
forced at $x$ and bounds the displacement from $F_{P Q}(z)$ by
$4h-1$. Theorem \ter{probe\_range} transfers gap at most $16h$ to
gap below $20h$ at this displacement. With distance at most $3h-1$,
\ter{same\_side} preserves a decision of gap greater than $8h$ and
\ter{probe\_stop} transfers a terminal gap of at most $4h$ along a
fixed path to at most $8h$.

Theorems \ter{neighboring} and \ter{shortest} concern an arbitrary
function assigning a list to each point. Suppose each set in a finite
chain has a prefix valid throughout that set, and consecutive sets
intersect. The first theorem compares consecutive prefixes up to any
common length. The second assumes an index attaining the smallest
length and proves that its prefix holds throughout the union. In
Lemma~\ref{lem:probe} the list is the deterministic execution with a
common forced first decision.

\pa{Transfer arithmetic}
The file \ter{Transfers.lean} imports \ter{Std}. In the namespace
\ter{Transfers}, theorem \ter{digit\_gate} assumes a positive place
value $D$, a digit $d\in\{0,1,2\}$, a threshold $q\in\{1,2\}$, and
a lower remainder $R$ and credit $A$ in $[0,2D/7]$. It proves that
$qD-A>0$, the first debit succeeds exactly for $d\ge q$ and the
two debits leave $R$ plus the selected credit. Theorem \ter{upward}
assumes $0<F<A$, $0\le X<A$ and $Z\ge A-F$ and checks the three
transfers changing a debit of $F$ into a credit of $A$. Theorems
\ter{downward} and \ter{downward\_action} assume $X,A\ge0$ and
$X+A<F$. They prove that the two tests agree and give the net
update. Theorem \ter{complement\_test} proves $Y\ge c$ iff
$X<C-c+1$ for integers with $X+Y=C$. These statements check local
arithmetic. The layered simulations and completeness proofs are
mathematical arguments in Section~\ref{sec:sc}.


\clearpage
\begin{thebibliography}{99}
\bibitem{AKS}
M.~Ajtai, J.~Koml\'os and E.~Szemer\'edi.
\href{https://doi.org/10.1145/800061.808726}{An $O(n\log n)$ sorting network}.
In \emph{STOC}, pp.~1--9, 1983.

\bibitem{Batcher}
K.~E. Batcher.
\href{https://doi.org/10.1145/1468075.1468121}{Sorting networks and their applications}.
In \emph{AFIPS Spring Joint Computer Conference}, pp.~307--314, 1968.

\bibitem{Blelloch}
G.~E. Blelloch.
\href{https://www.cs.cmu.edu/afs/cs/academic/class/15750-s09/www/Handouts/PrefixSumBlelloch.pdf}{Prefix sums and their applications}.
In J.~H. Reif, ed., \emph{Synthesis of Parallel Algorithms},
pp.~35--60. Morgan Kaufmann, 1993.

\bibitem{CFL}
S.~A. Cook, Y.~Filmus and D.~T.~M. L\^e.
\href{https://arxiv.org/abs/1208.2721}{The complexity of the comparator circuit value problem}.
\emph{ACM Transactions on Computation Theory} 6(4), 2014.

\bibitem{Gentry}
C.~Gentry.
\href{https://doi.org/10.1145/1536414.1536440}{Fully homomorphic encryption using ideal lattices}.
In \emph{STOC}, pp.~169--178, 2009.

\bibitem{GHI}
S.~Gupta, B.~Huang and R.~Impagliazzo.
The greedy coin change problem. \arref{2411.18137}, 2024.

\bibitem{HR}
J.~Holmgren and R.~Rothblum.
\href{https://doi.org/10.4230/LIPIcs.CCC.2024.11}{Linear-size Boolean circuits for multiselection}.
In \emph{CCC}, LIPIcs 300, article 11, 2024.

\bibitem{KS}
P.~M. Kogge and H.~S. Stone.
\href{https://doi.org/10.1109/TC.1973.5009159}{A parallel algorithm for the efficient solution of a general class of recurrence equations}.
\emph{IEEE Transactions on Computers} C-22(8), pp.~786--793, 1973.

\bibitem{Coil}
R.~Malik, B.~Delaware and M.~Kulkarni.
\href{https://raghav198.github.io/assets/papers/coil.pdf}{Coil: Compiling homomorphic circuits with control flow}.
Preprint.

\bibitem{Merrill}
W.~Merrill, H.~Jiang, Y.~Li, A.~W. Lin and A.~Sabharwal.
\href{https://proceedings.mlr.press/v306/merrill26a.html}{Why are linear RNNs more parallelizable?}
In \emph{ICML}, PMLR 306, pp.~88230--88260, 2026.

\bibitem{MMS}
T.~Mytkowicz, M.~Musuvathi and W.~Schulte.
\href{https://doi.org/10.1145/2541940.2541988}{Data-parallel finite-state machines}.
In \emph{ASPLOS}, pp.~529--542, 2014.

\bibitem{PT}
M.~P\u{a}tra\c{s}cu and M.~Thorup.
\href{https://doi.org/10.1109/FOCS.2014.26}{Dynamic integer sets with optimal rank, select, and predecessor search}.
In \emph{FOCS}, pp.~166--175, 2014.

\bibitem{Yang}
D.~Yang. Hard resets compose: Exact time-parallel spiking neurons via
piecewise-affine map scans. \arref{2612.11799}, 2026.
\end{thebibliography}
\end{document}